\documentclass{amsart}
\usepackage{amsmath,amssymb,booktabs,microtype,tikz}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\loss}{\operatorname{loss}}

\title[Joining cycles in tetrahedralizations]{Joining cycles and retaining tetrahedra in
Hamiltonian tetrahedralizations of convex three-polytopes}
\author{Nazeeh Abdul-Hadi}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
Given a tetrahedralization of a convex three-polytope, how many
of its cells must be replaced to obtain a Hamiltonian path in the
dual? We give local operations for joining cycles and determine
the exact minimum for a class of cones over polygon dissections into
fans. Each edge of the dissection tree has weight three or four,
determined by orientation tests. The loss for a Hamiltonian cycle
is the sum of the weights. For a path it is this sum less the
largest weight. The lower bounds allow every tetrahedralization on
the original vertices, including ones that discard all separating
sections. Every finite tree with at least one edge and every assignment
of the two weights occur. On chains the exact cost of prescribing
the end facets can exceed the free path cost by an arbitrarily
large factor. We give rational examples with quadrilateral facets.
\end{abstract}
\maketitle

\section{Introduction}

A \emph{mesh} of a convex three-polytope $P$ is a covering of $P$
by tetrahedra of positive volume using only vertices of $P$. Two
tetrahedra must intersect in the convex hull of their common
vertices, possibly empty. We call them cells. In the dual graph
each cell is a vertex, and sharing a triangular face gives an edge.
Sharing just an edge of the mesh does not suffice.
A \emph{traversal} is a Hamiltonian path in this dual. We also
consider Hamiltonian cycles and traversals whose two end cells
must own two specified triangular facets.

Fix an initial mesh $\mathcal T$. For a mesh $\mathcal U$ on the
same polytope write
\[
             \loss(\mathcal U)=|\mathcal T\setminus\mathcal U|.
\]
We minimize this number subject to each of the three requirements.
There is no restriction on the number of new cells or on how the
mesh is obtained. In particular a construction by flips needs a
lower bound that also applies to meshes found in other ways.

The initial meshes studied here have an especially simple cycle
cover. Each cycle goes around one edge from a common vertex $p$.
A triangle $pab$ separating two cycles gives an adjacency in the
dual. It is tempting to change just the two cells meeting there.
Their other triangulation has three cells. Two of the new cells
now carry all four connections to the outside. If these four
connections have to be used, the third cell cannot be visited.
We show when one more old cell suffices, and give a second
construction that uses two more. The two cases can occur
independently at every edge of a tree.

\subsection*{Main results}
In Section~\ref{sec:joins} we give a sufficient condition for
joining components of a spanning collection of cycles and at most
one path in an arbitrary mesh. In Sections~\ref{sec:tree}
and~\ref{sec:lower} we apply the operations to a tree of polygonal
chambers, each triangulated as a fan. Under the separation and
orientation conditions of Theorem~\ref{thm:tree}, each joint $e$
has a weight $c_e\in\{3,4\}$. With
\[
                  W=\sum_e c_e,\qquad M=\max_e c_e,
\]
the minimum loss is $W$ for a cycle and $W-M$ for a traversal.
The proof for paths uses a cut consisting of two triangles.
Its effect persists even when neither adjacent joint survives.

For chains, denote by $h_i$ the shorter of the two arc lengths
between the designated sides in chamber $i$, counting only
intervening sides. Theorem~\ref{thm:ends} gives the sharp bound
$\sum_i(h_i+1)$ for traversals with prescribed ends. We realize
the three optima simultaneously for any sequence $h_i\ge4$
and any sequence of joint weights. For example, on three
chambers with weights $3,4$ and both arc lengths $h$ in each
chamber, the two path costs are $3$ and $3(h+1)$.

\subsection*{Previous work}
The Open Problems Project~\cite{topp} asks whether every convex
three-polytope admits a mesh with a traversal. Arkin, Held,
Mitchell and Skiena~\cite{arkin} studied Hamiltonian triangulations
in connection with rendering. Chin, Ding and Wang~\cite{chin} and
Escalona, Fabila-Monroy and Urrutia~\cite{esc} give obstructions
to obtaining a traversal by pulling. The latter paper also allows
additional vertices. The unrestricted question on the original
vertices remains open.

The simple-polytope and two-plane constructions and an example of
incompatible paths at a triangular section are recorded
in~\cite{notes}. The case of maximum vertex degree four is
treated in~\cite{degree}. A cycle cover on its own leaves a connectivity
problem~\cite{cycles}. Prescribed paths through one edge star
are studied in~\cite{stars}, and paths in a cone on a disk with
two adjacent interior sites in~\cite{adjacent}. Here the centers of
two neighboring fans lie on opposite sides of a chord. We have
to decide what happens if that chord ceases to be part of the
mesh. The four-contact problem in~\cite{four} concerns the
pairings available over all fillings of certain regions. The
switches below exhibit particular pairings with a bound on
the loss.

The optimization in~\cite{insertion} changes the vertex set.
The weighted tree formula of~\cite{polygon} keeps the vertex set
and uses a common polygonal facet carrying attachments. Its
initial cells at the polygon and its optimization on the tree
are different from the cycles of fans considered here.
The disk result of~\cite{disk} allows prescribed crossings
without requiring that every triangle be visited. In this paper
the paths have to cover every cell, and both the cost and the
choice of connections matter.

\section{Local operations}\label{sec:joins}

We write $u_1\cdots u_s$ for the convex hull of the indicated
vertices. A contact is a triangular face on the boundary of a
union of cells. A path inside the union joins two contacts if its
end cells own them. One cell can own both, in which case the
path can be a singleton. In describing a visit through a region,
we count each used contact as one incidence. An internal visit
uses two incidences at each of its cells, including the contacts.

We use the following elementary flip. Suppose two tetrahedra
share a triangle and the segment between their opposite vertices
pierces the relative interior of the triangle at an interior point
of the segment. The union is a triangular bipyramid. The three
tetrahedra joining that segment to the three edges of the triangle
give another mesh of the union. Indeed subdividing the shared
triangle from the piercing point and coning to both tips
subdivides each of the three new tetrahedra into two. All exterior
faces of the bipyramid are unchanged. The replacement therefore
works inside an arbitrary mesh. The new cells have the same
intersections on the boundary as the indicated boundary complex,
and meet exterior cells face to face. More explicitly, an
intersection with an exterior cell is convex and is a union of
faces of the new cell in this boundary complex. A convex union
of faces of a simplex is a face.

\begin{lemma}\label{lem:switch}
Suppose the cells listed below occur in a mesh, with distinct
labels for distinct points. Suppose also that each flip specified
in the chosen case satisfies the strict piercing condition.
Start with $paxb,paby$ and $pawx$. The visits to be replaced
are the two-cell path
\[
              pwx\ \longrightarrow\ pawx,\ paxb\
                      \longrightarrow\ pxb
\]
and a visit to $paby$. In case \textup{(ii)} the latter visit
continues through a fourth cell $pbvy$.
\begin{enumerate}
\item[\textup{(i)}] If the second visit joins $pby$ to $pay$,
we may replace the three cells by six, joining $pxb$ to $pby$
and $pwx$ to $pay$.
\item[\textup{(ii)}] If the second visit runs from $pay$ through
$paby,pbvy$ to $pvy$, we may replace the four cells by seven,
joining $pwx$ to $pvy$ and $pay$ to $pxb$.
\end{enumerate}
In each case we use all new cells exactly once and preserve all
boundary triangles of the region.
\end{lemma}

\begin{proof}
Both operations start with the flips
\[
\begin{aligned}
       paxb,\ paby &\longrightarrow paxy,\ pbxy,\ abxy,\\
       paxy,\ pawx &\longrightarrow pway,\ pwxy,\ waxy.
\end{aligned}
\]

In (i) flip $waxy,abxy$ about $wb$. The new cells are
$awxb,awby,wxby$. Use the singleton $pbxy$ to join $pxb$ to
$pby$, and the following order from $pwx$ to $pay$,
\[
                    pwxy,\ wxby,\ awxb,\ awby,\ pway.
\]

In (ii) instead flip $pbxy,pbvy$ about $vx$. This gives
$pvbx,pvxy,vbxy$. The two orders, with contacts as stated, are
\[
               pwxy,\ pvxy \qquad\text{and}\qquad
               pway,\ waxy,\ abxy,\ vbxy,\ pvbx .
\]
One checks consecutive cells by their three common letters.
\end{proof}

For the same three old cells one can use a different exit at
the first cell. This time the order of the flips also changes.

\begin{lemma}\label{lem:turn}
Suppose $pawx,paxb$ join $pwa$ to $pxb$ and $paby$ joins
$pby$ to $pay$. If $wb$ pierces $pax$ and $wy$ pierces
$pab$, both strictly as above, a replacement by five cells
joins $pwa$ to $pay$ and $pxb$ to $pby$.
\end{lemma}
\begin{proof}
Perform the two flips
\[
\begin{aligned}
             pawx,\ paxb &\longrightarrow awxb,\ pawb,\ pwxb,\\
             pawb,\ paby &\longrightarrow awby,\ pway,\ pwby .
\end{aligned}
\]
Use the singleton $pway$ and the order
\[
                     pwxb,\ awxb,\ awby,\ pwby .
\]
The two ends of this order own $pxb$ and $pby$ respectively.
\end{proof}

\begin{theorem}\label{thm:join}
Let a mesh have a spanning collection of disjoint cycles and
at most one path. Take a set of operations of
Lemmas~\ref{lem:switch} and~\ref{lem:turn} with pairwise disjoint sets of old cells.
For each operation the indicated visits are to be subpaths
of two different components, using the four indicated contacts.
On the components draw an edge for each operation, joining the
components of its two visits. If this graph is connected,
the polytope has a mesh with a traversal. If all components
are cycles, it has a mesh with a Hamiltonian cycle.
\end{theorem}
\begin{proof}
Choose a spanning tree and perform its operations in any order.
Each unused tree edge joins distinct current components. Removing
the two visits from two cycles opens each into an exterior path.
Each new visit joins an end from one exterior path to an end
from the other. This makes a single cycle. When one component
is a path, its two remaining parts are joined through the opened
cycle, giving a single path with the original ends.

A contact shared with another operation stays a full triangle.
An operation keeps it active, even if the cell owning it changes.
Thus all unused operations can still be made. Induction gives
one component, and a cycle can be opened to give a path.
\end{proof}

In each operation the four specified contacts are essential.
For example, when the old two-cell visit uses $pwa$ instead
of $pwx$, the first lemma's order for (i) no longer works.
The second lemma requires its own piercing tests.

\section{A tree of fans}\label{sec:tree}

Place a vertex $p$ at the origin and choose coordinates in
which all other vertices have $z>0$. Project along rays from
$p$ to the plane $z=1$.
A nonzero vertex has the form $(q_1,q_2,1)/h$ with $h>0$.
Call $q=(q_1,q_2)$ its site and $h$ its height. Use the same
letter for a vertex and its site. The facets missing $p$ form
the far surface. They project centrally to a convex polygon
$R$. For each ray the last point of $P$ on it is determined by
an inequality not tight at $p$. Conversely any point in a facet
missing $p$ is last on its ray. Thus a triangulation of the far
facets without new vertices gives a triangulation of $R$, and
coning back from $p$ gives a mesh.

We make the following assumptions on this initial mesh.
\begin{enumerate}
\item The rim of $R$ is strictly convex. Each rim side coned
from $p$ is a triangular facet.
\item A nonempty set of nonintersecting interior chords dissects
$R$ into convex polygons called chambers. Each has a single
interior site, its center. The triangles in the chamber are
the fan from its center to all its sides. We call each triangle
a sector and its cone an old cell. The side of the chamber
names both.
\item Between consecutive chord sides in cyclic order around
any chamber there are at least four rim sides. With just one
chord side, count all remaining sides. Each chord sector and
its two immediate neighbors in each incident chamber are
triangular facets of $P$ on the far surface.
\end{enumerate}
The other sectors may subdivide polygonal facets. The
dissection has a tree $T$ with one node per chamber and one
edge per chord. This follows by adding the chords one at a time,
each splitting one polygon in two. Call the two chambers at
a chord, together with their common interface, a joint.

\subsection{Two signs at a corner}
Write $[ijk]$ for twice the signed area of a projected triangle.
Write $D(i,j,k,l)$ for the determinant with rows
$(1,q_1,q_2,h)$, in the specified order, using $(0,0,0,1)$
for $p$. Thus $D(i,j,k,p)=[ijk]$. This determinant differs
from the spatial determinant with rows $(1,X,Y,Z)$ by a
common sign and positive row factors. For a positively oriented
true triangular far facet $ijk$ it is positive at every other
vertex. We use the orientation of the plane for both signs,
reversing both if the orientation is reversed.

Let the chord be $ab$ and the two centers $x,y$. Choose one
endpoint, say $a$, and one side, say the chamber with center
$x$. We call this choice a corner. Let $w$ be the neighbor
of $a$ in that chamber other than $b$. Use the orientation
for which $awx,axb,aby$ are positive
(Figure~\ref{fig:corner}). The two tests are
\begin{equation}\label{eq:sign}
                   [wxy]>0,\qquad D(w,x,b,y)>0 .
\end{equation}
There are four choices of corner. A corner and the one
obtained by changing both the endpoint and the chamber are
\emph{opposite}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.95cm,y=.91cm,line join=round,
   every node/.style={font=\small}]
\foreach \i in {0,1}{
\begin{scope}[xshift=\i*6.5cm]
\coordinate (a) at (0,1.6);
\coordinate (w) at (-2.05,1.14);
\coordinate (x) at (-1.42,0);
\coordinate (b) at (0,-1.6);
\coordinate (y) at (1.42,0);
\coordinate (v) at (2.05,-1.14);
\draw (a)--(w)--(x)--(b)--(v)--(y)--cycle;
\ifnum\i=0
  \draw (a)--(x) (b)--(y);
  \draw[very thick] (a)--(b);
\else
  \draw (w)--(y) (v)--(x);
  \draw[very thick] (x)--(y);
\fi
\foreach \u/\dir in {a/above,b/below,w/above left,v/below right,x/left,y/right}
  \fill (\u) circle (1.4pt) node[\dir] {$\u$};
\end{scope}
}
\end{tikzpicture}
\caption{The four old sectors and the link of $p$ after
operation \textup{(ii)}. The four contacts are over the sides
$wx,xb,vy,ya$. For operation \textup{(i)} the sector $bvy$
is outside the replacement.}
\label{fig:corner}
\end{figure}

Assign the edge $e$ of $T$ weight $c_e=3$ if some corner passes
both tests in~\eqref{eq:sign}. Otherwise set $c_e=4$.
For the upper bounds we impose one additional condition,
\begin{equation}\label{eq:opposite}
\begin{gathered}
\text{at every joint of weight four, two opposite corners}\\
\text{pass the first test in~\eqref{eq:sign}.}
\end{gathered}
\end{equation}

\begin{theorem}\label{thm:tree}
Under the three assumptions at the start of this section and
condition~\eqref{eq:opposite}, the exact minimum losses are
\[
\begin{array}{ll}
\text{Hamiltonian cycle} & W=\displaystyle\sum_{e\in E(T)} c_e,\\[3pt]
\text{Hamiltonian path} & W-M,\quad M=\displaystyle\max_{e\in E(T)}c_e .
\end{array}
\]
Both lower bounds hold without~\eqref{eq:opposite}.
The optimization is over all meshes of $P$.
\end{theorem}

\begin{lemma}\label{lem:geo}
If a corner passes both tests it admits operation \textup{(i)}.
Opposite corners passing the first test admit
operation \textup{(ii)}.
\end{lemma}
\begin{proof}
The chambers at $ab$ have convex union, since all their
corners are on the strictly convex rim. The projected segment
$xy$ crosses $ab$ in its relative interior. On the ray of
the crossing, the spatial point of $xy$ is strictly before the
point of $ab$. Indeed $ab$ is an exposed edge of $P$, so
the latter point is last on its ray and is not in $xy$.
This proves strict piercing of $pab$.

The first test says that $awxy$ is strictly convex in
projection. In fact $[awx]>0$, $[xya]>0$ by the crossing,
and $[yaw]>0$ since $aw$ is a rim side. The fourth sign is
the test itself. The projected diagonals $wy,ax$ therefore
cross. The exposed edge $ax$ gives strict piercing of $pax$
as above. This also applies at the opposite corner for (ii).

For the remaining flip in (i) use the order $a,w,x,b,y$.
All five increasing four-row determinants are positive.
For the four containing $a$ this follows from the supporting
triangles $awx,axb,aby$, and the fifth is the second test.
The alternating cofactors give an affine dependence of the
spatial points after multiplying the coefficients by the
corresponding positive heights. Its signs alternate and all
coefficients are nonzero. Separating the odd and even positions
and normalizing gives an interior point of $wb$ in the
relative interior of $axy$. This is precisely the last flip.
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:tree}]
In each chamber traverse the old cells cyclically, using their
common radial triangles through $p$ and the center. At a joint
these cycles visit the sectors in the orders of
Lemma~\ref{lem:switch}, up to reversal. Lemma~\ref{lem:geo}
gives the required flips. The old cells used at distinct joints
are disjoint by the gap assumption. By Theorem~\ref{thm:join}
performing all the operations gives a cycle. The replaced
cells are absent from the result, since each replacement
removes precisely the indicated old cells and different regions
have disjoint interiors. The cost is $W$.

Omit a joint of largest weight. The same procedure gives
a cycle on each of the two sides. Each cycle contains the
old owner of the omitted interface on its side. Open each
cycle by deleting one link incident to this owner. Joining
the two owners through $pab$ gives a traversal of cost $W-M$.
\end{proof}

\section{Lower bounds for arbitrary meshes}\label{sec:lower}

We call a triangle \emph{retained} when it is a face of a cell
in the new mesh. An old cell is retained when it occurs in the
new mesh. Fix an arbitrary traversal or Hamiltonian cycle.
In the path case choose a generic point in the interior of each
end cell, avoiding the faces of the old mesh. Call these the
endpoints. They have well-defined locations in old cells and
chambers. Represent the traversal by a curve passing transversely
through the relative interiors of its successive shared faces
and otherwise through cell interiors. This can be done using
line segments inside each cell.

\begin{lemma}\label{lem:cuts}
A retained interface $pab$ at a joint separates the two
endpoints of a traversal and precludes a Hamiltonian cycle.

In one chamber take two retained cells on distinct rim sides.
Suppose neither is an end cell. Choose a spoke from each sector,
ending at distinct rim vertices $u,v$. The two triangles $pxu$
and $pxv$, where $x$ is the center, cannot separate the
endpoints of the traversal.
\end{lemma}
\begin{proof}
Projection identifies $P\setminus\{p\}$ with
$R\times(0,1]$ by recording the fraction of the distance
to the far point on a ray. The far point varies continuously
by the triangulation of the far surface. An interface is
the entire section in its plane. Indeed the line through
$ab$ meets $R$ in just that segment and the edge $ab$ is
on the far surface. Thus its dual edge is the only passage
between the two open sides. Both sides are nonempty. This
proves the first assertion.

The two spokes form a simple arc between $u,v$ through $x$.
Its inverse image, with $p$ added, is exactly the two radial
triangles. They are retained because the two cells are.
Each cell has its base and its face on the rim in the outer
boundary of $P$. Both radial faces must therefore be used at
an internal visit. The curve crosses the separating surface
twice and cannot cross it anywhere else. Hence its endpoints
are on the same side. This reasoning also applies if the
spokes are collinear.
\end{proof}

For an edge $e$ define $\mathcal N_e$ to consist of the two
old owners of its interface together with the first two cells
in each direction from each owner in its chamber cycle.
There are ten cells. These sets are disjoint since each gap
has length at least four. Let $n_e$ count the endpoints lying
in the old cells of $\mathcal N_e$, and take $n_e=0$ in the
cycle case.

\begin{lemma}\label{lem:local}
If the interface at $e$ is absent then at least $c_e-n_e$
old cells of $\mathcal N_e$ are absent.
\end{lemma}
\begin{proof}
The two owners are certainly lost. First suppose that all
four immediate neighbors remain. The union of the two owners
has four radial triangles against the neighbors and two
true triangular facets on its remaining boundary. These
walls force the region to be a union of whole new cells.
Indeed no cell interior can cross any of the four retained
triangles. No further vertex is available inside or on this
region, by extremality of every vertex of $P$.

The region is the bipyramid of the first flip. Its only
filling without the interface is the three cells about $xy$.
For instance any four of its five vertices either contain
$pab$ or contain $xy$ and two of $p,a,b$. In the second
case all three choices are needed to cover the boundary.
The two cells $paxy,pbxy$ carry the four contacts to the
retained neighbors. Each of those neighbors must use its
contact unless it is an end cell. If $r$ neighbors are ends,
at most $r$ incidences of $paxy,pbxy$ are available to the
third cell $abxy$. This cell has no other possible links.
It needs two incidences, or one if it is itself an end.
Thus at least two endpoints belong to $\mathcal N_e$.

If an immediate neighbor is also lost, the only case left
to exclude is weight four with exactly three losses and
$n_e=0$. Relabel so that $pawx$ is the additional missing
cell and let $K$ be the union of the three old cells. The
four contacts are now
\[
                        pwx,\quad pxb,\quad pby,\quad pay .
\]
Their exterior neighbors are retained cells on rim sides
within $\mathcal N_e$. They have two boundary faces each,
so all four contacts must be used. These four triangles,
$pwa$ and the three true bases wall off $K$ as before.
Again all available vertices belong to the old cells in $K$.

There are two paths in $K$, each with one contact on either
side of the original interface. To see this, no end is in
$K$, and a separate cycle there is impossible. Outside $K$
no cell can have interior points on opposite sides of the
interface plane. The entire section is $pab$, whose relative
interior is interior to $K$. Hence pairing back to the same
side at each visit cannot connect the traversal or cycle.

Look at the link of $p$ in the filling of $K$. It projects
to a triangulation of the pentagon $awxby$, possibly
nonconvex, on those five sites alone. Indeed the lateral
triangles are fixed and a sufficiently small section at $p$
meets just the cells incident to $p$. The diagonal $ab$
is absent. If there is a diagonal at $b$, it must be $bw$.
Then $wxb$ is a triangle of the link. Its cell $pwxb$ owns
both $pwx$ and $pxb$, forcing a return to the same side.

Otherwise $xby$ occurs and $pbxy$ owns both $pxb$ and $pby$.
In the remaining quadrilateral $awxy$ the diagonal $ax$ would
retain $pawx$. Thus $wxy$ is present and $[wxy]>0$. A cell
across $xby$ from $pbxy$ must have tip $a$ or $w$.
With tip $a$ the cell $abxy$ has two outer faces and cannot
use the face to $pbxy$, which has already used both of its
contacts. At most one incidence remains, impossible. With
tip $w$ the opposite-side condition gives
\[
                D(x,b,y,w)<0<D(x,b,y,p).
\]
This is the second test of~\eqref{eq:sign}, contrary to
weight four. This proves the lemma.
\end{proof}

\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:tree}]
A Hamiltonian cycle leaves no interface by
Lemma~\ref{lem:cuts}. Summing Lemma~\ref{lem:local} gives $W$.

For a path let $I$ be the path in $T$ between the two chambers
containing the endpoints, and write $d=|E(I)|$. Every edge
outside $I$ has lost its interface by Lemma~\ref{lem:cuts}.
If $d=0$, summation gives at least $W-2\ge W-M$. Suppose
$d\ge1$. Charge the losses in $\mathcal N_e$ for $e$ outside
$I$. We next account for the possible discounts $n_e$.

An endpoint counted in a discount lies in an end chamber of
$I$. The two rim sectors immediately next to the unique
side of $I$ there are outside all charged neighborhoods,
since the gaps have length at least four. If both sectors
were retained, neither could be an end cell. The two spokes
to the ends of this side would give the cut of
Lemma~\ref{lem:cuts}, separating this endpoint from the other.
In fact the selected spokes bound the sector at the side of
$I$, and the other endpoint is beyond that side. At least
one of the two uncharged sectors is lost. This compensates
the discount. The end chambers are distinct and each endpoint
can be counted at most once.

Finally consider an internal chamber of $I$. Between the two
sides of $I$ there are two open arcs on its boundary.
Each contains at least four rim sectors outside all charged
neighborhoods. An arc with no intervening joint has at least
four rim sides. Otherwise the gaps next to its two ends each
supply at least two uncharged rim sides. A retained one on
each arc would give a cut separating the endpoints, again
impossible by Lemma~\ref{lem:cuts}. There are at least four
additional losses here. These counts are disjoint and give
\[
 \loss(\mathcal U)\ \ge\
       W-\sum_{e\in E(I)} c_e +4(d-1)\ \ge\ W-M .
\]
In the last inequality keep one weight on $I$ and bound the
other $d-1$ by four.
\end{proof}

\section{Prescribing the ends}\label{sec:ends}

Suppose $T$ is a path on $k\ge2$ chambers, numbered in
order. In the first and last chambers designate one extra rim
side each. Treat these as additional chord sides for the gap
condition only. Thus each chamber has two designated sides,
counting its chords, and both open arcs between them have
at least four sides each. Let $h_i$ be the minimum of the
two arc lengths in chamber $i$. Prescribe the facets obtained
by coning the two extra sides from $p$ as the end facets
of the traversal.

\begin{theorem}\label{thm:ends}
Every mesh with such a traversal has loss at least
$\sum_{i=1}^k(h_i+1)$. Equality holds if in each chamber a
shortest arc together with one of its adjoining designated
sides gives a strictly convex union of sectors in projection,
all with true triangular bases. Neither assertion needs
condition~\eqref{eq:opposite}.
\end{theorem}

\begin{proof}
Choose the endpoints just inside the two prescribed facets,
near their relative interiors. They may be chosen in the
old sectors owning those facets, even when the owners have
changed. Consider any chamber. If a rim sector of each open
arc is retained, neither can be an end. The two radial
triangles in Lemma~\ref{lem:cuts} separate the prescribed
ends, a contradiction. Hence at least one entire open arc
is lost.

Suppose that nothing else in the chamber is lost. The two
designated owners remain, as does the whole path around the
complementary open arc. Its internal cells have two boundary
faces each, forcing all the links of this path up to and
including its contacts with the designated owners. Each
designated owner has its remaining incidence occupied by a
retained bridge or by a prescribed endpoint. But the lost arc
has positive volume, contains neither endpoint and is separated
from the rest of the solid by two radial triangles retained
at the designated owners. Its other boundaries are on the
outside of $P$, including when a facet is polygonal. No visit
can reach this region. This contradiction proves the bound
in each chamber.

For the construction write $h=h_i$ and take a convex run as
in the hypothesis. Its polygon, starting at the center, has
vertices $x,v_0,\ldots,v_{h+1}$ in order, with $v_0v_1$ the
chosen designated side. Start with a path of old cells
through both designated owners and all sectors on the
opposite arc. We will include the missing sectors one at a time,
preserving both terminal faces.

For $1\le j\le h$ flip the current cell $F_{j-1}=pxv_0v_j$
and the next cone $pxv_jv_{j+1}$ to
\[
       A_j=xv_0v_jv_{j+1},\qquad B_j=pv_0v_jv_{j+1},\qquad
       F_j=pxv_0v_{j+1}.
\]
The projection of $v_0v_{j+1}$ crosses $xv_j$ by strict
convexity. The latter is an exposed edge, so the spatial
segment pierces $pxv_j$. Replace the initial visit to
$F_0$ by $B_1,A_1,F_1$, entering at $pv_0v_1$ and leaving
at $pxv_0$. In the subsequent steps replace $F_{j-1}$ by
\[
 \begin{cases}
      A_j,B_j,F_j & \text{if its predecessor is }A_{j-1},\\
      B_j,A_j,F_j & \text{if its predecessor is }B_{j-1}.
 \end{cases}
\]
The incoming face is respectively $xv_0v_j$ or $pv_0v_j$.
The outgoing face remains $pxv_0$ in both cases.
Exactly $h+1$ old cells have been lost. Orient the chamber
paths in chain order and join them at the interfaces.
\end{proof}

\section{Realizing the weights}\label{sec:rational}

We use a simple observation about heights. A lower supporting
plane of a lifted subdivision is the graph of an affine
function $\ell(q)=a q_1+b q_2+c$ with $\ell(q)\le h$ at
every site. If all heights are positive it gives the spatial
support $aX+bY+cZ\le1$ of the polytope on the points
$(q_1,q_2,1)/h$ and $p$. Equality holds at exactly the
corresponding vertices. Conversely a subdivision of the
projected polygon covered by such lower faces gives the whole
far surface. A supporting line at a rim side gives a supporting
plane through $p$. Thus a strictly convex rim and the indicated
lower faces verify all the facets. In the constructions each
rim site is extreme by its rim supports and each center by
the distinct incident far supports. A common translation of
all heights ensures positivity without changing any of the
tests. For $[ijk]>0$ the sign of $D(i,j,k,l)$ is the sign of
$h_l-\ell(q_l)$ for the plane through $i,j,k$.

\begin{theorem}\label{thm:any}
Every finite tree with at least one edge, with the cyclic orders
at its nodes prescribed, occurs in Theorem~\ref{thm:tree} with
any assignment of weights three and four. One may choose
arbitrary gap lengths of at least four, rational coordinates
and triangular facets.
\end{theorem}
\begin{proof}
Root the tree. Use a circle with dense rational points, for
example the unit circle parametrized by
\[
             \left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right).
\]
Start with the polygon of the root on this circle, with the
chosen number of sides, and a rational interior center.
Use level heights on the rim and a lower height at the
center. This makes the fan strictly convex across all
interior edges in the lifted subdivision.

For each child insert its new vertices in the unused arc
of the circle beyond its designated side $ab$. The open arc
is disjoint from all arcs reserved for other branches.
Write $x$ for the old center. Use the required number of
points for the child polygon, reserving the positions
immediately next to $a$ and $b$ for the moment. At least
one other new point can already be placed, since a leaf
has at least four rim sides. Choose a rational center $y$
just across $ab$, near its midpoint, strictly inside the
polygon on $a,b$ and the points already placed. Now choose
the two reserved neighbors sufficiently close to $a,b$.
In particular at $a$ the new neighbor $w$ is strictly
on the same side of the line $by$ as $a$. Require also the
analogous condition at $b$.

Both corners on the new side pass the area test, by closeness
to $a,b$ and strict crossing of $xy$ with $ab$. At least
one old corner passes it. In the old polygon the line $xy$
meets the boundary at an interior point of $ab$ and at
one point on the other boundary arc. The two subarcs from
$a$ and $b$ to their respective old neighbors on this arc
are disjoint. At least one misses the line. Consequently
there is always an opposite pair passing the area test.

Let $L$ be the affine plane of heights through $a,b,x$,
viewed as a function on the projection plane. Choose
\[
               h_y=L(y)+\lambda,\qquad \lambda>0.
\]
Put the new rim heights on the plane through the old values
at $a,b$ and value $h_y+\gamma$ at $y$, where $\gamma>0$.
All new fan edges then have a strict convex crease, as does
$ab$. These conditions suffice for the piecewise affine
function to be convex with precisely the chosen triangles
as lower facets. Indeed the slope strictly increases across
each edge on a generic transverse segment. Taking limits gives
convexity on all segments. Contact of a triangle's plane with
a point beyond the triangle would force equality along a
segment from a generic interior point, contradicting strictness
at its first crossing.

To arrange weight four fix $\gamma$ and take $\lambda$
sufficiently small. At $\lambda=0$ the four lifted sites
$a,b,x,y$ lie on $L$. The two old neighboring heights are
strictly above $L$ by the old strict creases. The two new
neighboring heights are also strictly above $L$, since their
plane agrees along $ab$ and rises above $L$ on the new side.
In all four tests the neighbor is thus above the graph through
the two centers and the opposite endpoint, making the second
sign negative. Strict inequalities persist for small
positive $\lambda$.

To arrange weight three instead fix $\lambda>0$. At
$\gamma=0$ the new neighbor $w$ of $a$ lies on the graph
through $a,b,y$. The old center $x$ is strictly above this
graph, by the crease across $ab$. The line $by$ puts $x$
and $a$ on the same side, since $xy$ crosses $ab$. By the
choice of $w$ this is also its side. The graph through
$y,b,x$ is therefore strictly higher at $w$ than the graph
through $a,b,y$. In the orientation of the new corner
this gives $D(w,y,b,x)>0$. The sign persists for sufficiently
small positive $\gamma$.

Use rational parameters throughout. Subsequent attachments
do not change the sites, triangles or heights used in any
earlier test. The gaps ensure that the neighboring sectors
at each attachment stay on rim sides. The height observation
at the start of this section now gives the asserted polytope.
\end{proof}

\subsection{Chains with specified arc lengths}

The following construction also allows some prescribed
coplanarities. For each choice of lengths, the rim labels,
the faces and the old mesh as a complex can be kept the same
while the costs are changed.

\begin{theorem}\label{thm:chain}
Let $k\ge2$ and let $h_1,\ldots,h_k$ be integers at least
four. Prescribe any $k-1$ weights in $\{3,4\}$, and choose any
subset of the $k$ chambers. There is a rational realization
satisfying the equality conditions of
Theorems~\ref{thm:tree} and~\ref{thm:ends}, with both open
arcs of length $h_i$ in chamber $i$. It has one quadrilateral
facet in each chosen chamber and all remaining facets triangular.
\end{theorem}

\begin{proof}
Put
\[
 s_i=1/h_i,\quad s=\min_i s_i,\quad \delta=s/2,\quad
 \alpha=\delta^2,\quad H=100(k+1)^2.
\]
Use the two rim curves and heights
\[
       U(t)=(t,H-t^2),\qquad L(t)=(t,t^2-H),\qquad h=1+t^2.
\]
Over $[i-1,i]$ use steps of length $s_i$ on both curves,
including both endpoints. If $i<k$ and the joint at $i$ has
weight three, move the last interior upper point from
parameter $i-s_i$ to $i-\delta$, using the same curve and
height rule. The center $x_i$ has site $(m_i,0)$ and height
\[
                   1+m_i^2-\tfrac14+\alpha,\qquad
                   m_i=i-\tfrac12 .
\]
The rim is strictly convex by the two parabolas. The joint
and end sides are the vertical segments at integral parameters.

\subsubsection*{Supports}
Subtract one from the heights for these checks. At a vertical
side $t=j$ the planes to the incident centers are
\[
                 2jt-j^2\ \pm\ 2\alpha(t-j),
\]
taking the sign toward the corresponding chamber. All other
rim sites are strictly above, since every nonzero horizontal
distance from $j$ is at least $\delta>2\alpha$. For any other
center write $r=m_l-j$. The difference is
$r^2-1/4+\alpha\mp 2\alpha r$, strictly positive for the
opposite center at distance $1/2$ and for $|r|\ge3/2$.

Take consecutive upper parameters $a,b$ in chamber $i$.
Let $\ell$ be the secant of $t^2$ on this interval. The
plane through the two sites and $x_i$ is
\begin{equation}\label{eq:planes}
  \ell(t)+c\bigl(\ell(t)+y-H\bigr),\qquad
  c=\frac{\ell(m_i)-m_i^2+1/4-\alpha}{H-\ell(m_i)}.
\end{equation}
Here $0<c<1$. Indeed
$(m_i-a)(m_i-b)\le1/4-\delta/2$, since if both factors
have the same sign their absolute values are at most $1/2$
and the smaller is at most $1/2-\delta$. We have
$\ell(m_i)\ge m_i^2-1/4\ge0$ and
$\ell(t)\le2k^2$ for $0\le t\le k$.
The excess of an upper site over the plane is
$(1+c)(t-a)(t-b)$. At a lower site add $2c(H-t^2)$ to
this expression. A center in any other chamber is strictly
above the plane because $(m_l-a)(m_l-b)\ge1/4$ and the
correction to $\ell$ in~\eqref{eq:planes} is negative
there. For consecutive lower parameters use the same formula
with $-y$ in place of $y$, interchanging the roles of the
two rims.

To check the opposite rim, only sites strictly between $a,b$
in parameter need attention. For a moved upper site in a lower
interval, the interval is $[i-s_i,i]$ and
$c\ge(s_i/2-\alpha)/H$. The possible deficit is at most
$(1+c)s_i^2/4$. For a lower site inside an upper interval,
the latter must be $[i-2s_i,i-\delta]$ and
$c\ge(s_i-\alpha)/H$, since
$(1/2-2s_i)(1/2-\delta)\le1/4-s_i$.
The deficit is at most $(1+c)s_i^2$. Both deficits are
strictly smaller than $2c(H-t^2)$ using $H-t^2\ge0.99H$,
$\alpha\le s_i^2/4$ and $s_i\le1/4$.

\subsubsection*{Polygonal facets}
In each selected chamber raise the lower height at
$t=i-1+2s_i$ to the plane through $x_i$ and the lower
sites at $i-1+s_i,i-1+3s_i$. Use the lower version of
\eqref{eq:planes} for this larger interval. The numerator
of $c$ is now $2s_i-3s_i^2-\alpha\ge s_i$, and the rise
is $(1+c)s_i^2$. The opposite rim is strictly above the
new plane by the same deficit estimate. The only intermediate
lower site has just been put on the plane. The three lower
sites together with the center form a strictly convex
quadrilateral, since the middle lower site and the center
are on opposite sides of the chord. All the other supporting
planes except the two replaced triangles at each changed
site remain supporting with the same contacts. In particular
the sectors nearest the vertical sides are unchanged.
Use the original spoke to triangulate each quadrilateral.

\subsubsection*{Weights and end runs}
All four corners at each joint pass the area test, since
the two centers lie on a horizontal line. Subtract the
tangent to $1+t^2$ at $t=j$ from the heights. The two
centers at the joint now have height $\alpha$ and the two
sites of the joint have height zero. At a tested neighbor
with parameter $t$, the plane through the centers and the
opposite endpoint has height
\[
                \alpha\left(1+\frac{H-t^2}{H-j^2}\right),
\]
strictly between $\alpha$ and $3\alpha$. The actual height
is $(t-j)^2$. When all four distances are at least $s$,
no second test succeeds. In the other case the moved upper
neighbor has distance $\delta$ and height $\alpha$, so its
second test succeeds.

For the prescribed traversal take the upper arc with the
right designated side in each chamber. The center $x_i$ is
strictly below the chord $U(i-1)L(i)$, since the chord has
positive ordinate at $m_i$. The upper arc and the right side
are the opposite chain of the strictly convex rim above that
chord. Replacing the chord by the two spokes to $x_i$ gives
a strictly convex polygon. At the two endpoints this also
follows from the rim supports and the fact that $x_i$ is
interior to the chamber. The bases along this run are all
triangles. This proves the equality assertions.
\end{proof}

\section{Checks and scope}\label{sec:scope}

Table~\ref{tab:examples} gives orders on the same vertices for
the different objectives. The examples and their replay
programs are available in~\cite{data}. The column $f$ counts
quadrilateral facets. Each pair in the last three columns
gives the number of cells in the new mesh followed by the
number of old cells lost. Dashes indicate that no end facets
were specified.

\begin{table}[htbp]
\caption{Exact examples.}\label{tab:examples}
\centering
\begin{tabular}{lrrrccc}
\toprule
Weights & Vertices & $f$ & Old cells & Cycle & Path & Fixed ends \\
\midrule
$3$       & 21 & 0 & 20 & $23,3$  & $20,0$ & $28,10$ \\
$4$       & 21 & 0 & 20 & $23,4$  & $20,0$ & $28,10$ \\
$4,3,4$   & 47 & 4 & 48 & $57,11$ & $54,7$ & $68,24$ \\
$3,4$     & 72 & 1 & 72 & $78,7$  & $75,3$ & $105,36$ \\
$3,4,4$   & 35 & 0 & 36 & $45,11$ & $42,7$ & --- \\
$4,3,4,3,3$ & 57 & 0 & 60 & $75,17$ & $72,13$ & --- \\
\bottomrule
\end{tabular}
\end{table}

The first four examples use Theorem~\ref{thm:chain}, with
arc lengths $(4,4)$, $(4,4)$, $(4,7,5,4)$ and $(11,11,11)$.
In particular the first two have identical face incidences and
different minimum losses for cycles. This difference concerns
the realization of a fixed complex. The last two examples have
a vertex of degree three in the dissection tree. They use
the construction of Theorem~\ref{thm:any} with rational points
on a parabola instead of a circle. Use the unused intervals
on the parabola for attachment and leave the closing side of
the root polygon on the rim.

The generator uses rational heights and records homogeneous
integer coordinates and complete cell lists. An independent
replay reads those lists and computes the weights from
determinants. It checks the support sets, the gap and
convexity tests, the old fan structure, the retained interfaces,
the cells and the paths. In particular it checks all cell
pairs for intersection in their common face and compares
the exact volume with the volume of the hull. The intersection
test uses the affine circuits on four and five points,
including coplanarities, as in~\cite{disk,polygon}.

A further local check for Lemma~\ref{lem:local} enumerates
subsets of the available tetrahedra. Exclude the old cells
of the region and cells containing the absent interface.
Require each boundary face once and every other used triangle
twice. These necessary conditions leave one incidence list
on the five vertices and four on the six vertices. With all
four ports in use, only one list on the six vertices allows a
pair of spanning paths linking opposite sides, and none does
on the five vertices. The proof also needs the two strict
orientation signs for the surviving list. They are derived
in Lemma~\ref{lem:local}, independently of this check.

\subsection*{Formal verification}
The Lean~4 files in~\cite{data} use the real-coordinate
definition of a mesh, including exact coverage and pairwise
intersection in the common face. The formal result for a
retained triangular section in~\cite{polygon} gives the
bridge obstruction. The new result treats the cut by two
radial triangles of Lemma~\ref{lem:cuts} with noncollinear
spokes. In coordinates with $p=0$ use linear forms $L,R$
whose zero planes contain the triangles, with signs chosen
toward the smaller sector. The two triangles must be exactly
the cuts of the solid by
\[
       \{L=0,\ R\ge0\},\qquad \{R=0,\ L\ge0\}.
\]
These are geometric inputs. In the application they follow
by projection, since the line from the center through a rim
vertex ends there in the polygon. One may choose noncollinear
spokes in the cuts used for the lower bounds, or use the
planar argument of Lemma~\ref{lem:cuts} in the collinear case.

Under the stated half-plane conditions the formal proof
shows that a cell meeting the open sector is contained in
its closure, that a change of side requires one of the two
triangles, and that a path using both has its end cells on
the same side. It also proves that a cell with two boundary
faces at an internal position forces use of both remaining
faces. The counting on the tree, the constructions and their
realization are written proofs. The computations in
Table~\ref{tab:examples} use separate exact arithmetic.

\subsection*{Limitations}
Theorem~\ref{thm:join} requires enough disjoint operations with
the right four contacts. The cost formulas require the indicated
initial mesh and spacing, and the cycle construction also needs
the indicated orientation tests. The prescribed-end lower bound
permits a much smaller cost when the endpoint condition is
removed. It supplies no obstruction to the unrestricted path
in Problem~29.

\subsection*{Contributions}
Nazeeh Abdul-Hadi selected the problem, set the exact geometric
and verification requirements and directed the study of the
endpoint data needed for gluing. OpenAI Codex developed the
arguments, manuscript, programs and formal proofs. Separate
Codex readings served as internal reviews.

\end{document}